\documentclass[11pt]{amsart}
\usepackage[margin=2.5cm]{geometry}
\usepackage{amssymb,listings}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\vol}{\operatorname{vol}}

\title{New upper bounds for the sausage catastrophe in four dimensions}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID 0009-0009-1526-1178}
\date{3 January 2027}

\begin{document}
\begin{abstract}
Let $n_4^*$ be the least $n$ for which a densest packing of $n$ unit balls in $\mathbb{R}^4$
is not a sausage, and $N_4^*$ the least $N$ such that this holds for every $n\ge N$.
The best published bounds are $n_4^*\le 338\,196$ and $N_4^*\le 516\,946$ (Chun).
We prove $n_4^*\le 326\,430$ and $N_4^*\le 347\,265$. The packings are subsets of the
lattice $D_4$ cut out by polytopes whose $24$ facets are parallel to those of the $24$-cell,
with independently chosen offsets. Each inequality is certified by an exact lattice-point count
and an interval enclosure, at $60$ digits, of the Steiner volume $V(P+B^4)$.
The data and a verifier are included.
\end{abstract}

\maketitle

\section{Introduction}

For a finite set $C\subset\mathbb{R}^4$ with pairwise distances at least $2$ (a packing set of the
unit ball $B^4$), put $\delta(C)=|C|\,\kappa_4/V(\operatorname{conv}C+B^4)$, where $\kappa_j$ is
the volume of the unit $j$-ball. A \emph{sausage} $S_n$ is a set of $n$ collinear centres at
consecutive distance $2$; $V(S_n+B^4)=\kappa_4+2(n-1)\kappa_3$. Following Chun
\cite[Def.~1.4]{Chun}, let $k(4,n)$ be the largest dimension of a densest $n$-point packing set, and
\[
n_4^*=\min\{n: k(4,n)>1\},\qquad N_4^*=\min\{N: k(4,n)>1\ \text{for all}\ n\ge N\}.
\]
Wills' sausage catastrophe is the fact that $n_4^*$ is huge. Gandini and Zucco \cite{GZ} showed
$n_4^*\le 375\,769$, and Chun \cite{Chun} obtained $n_4^*\le 338\,196$ and $N_4^*\le 516\,946$.
The best lower bound is $n_4^*\ge 5$ (Betke--Gritzmann).

\begin{theorem}\label{thm:n}
$n_4^*\le 326\,430$.
\end{theorem}

\begin{theorem}\label{thm:N}
$N_4^*\le 347\,265$.
\end{theorem}

Both results are \textbf{verified by computation} (exact arithmetic and interval arithmetic); see
Section~\ref{sec:cert}. Nothing in this note has been checked by a third party.

\section{The polytopes}

Let $L=\{x\in\mathbb{Z}^4: x_1\equiv x_2\equiv x_3\equiv x_4 \pmod 2\}$. This is a copy of $D_4$
with minimal norm $4$, so $L$ is a packing set of $B^4$. Its $24$ minimal vectors are
$\pm2e_i$ and $(\pm1,\pm1,\pm1,\pm1)$, and their convex hull, dilated by $m$, is the $24$-cell
$Y_m=\{x: |x_i|+|x_j|\le 2m\}$ used in \cite{GZ,Chun}.

List the $24$ vectors $u_1,\dots,u_{24}$ of the form $s e_i+t e_j$ ($i<j$, $s,t\in\{\pm1\}$) in the
order: pairs $(i,j)$ lexicographically $(1,2),(1,3),\dots,(3,4)$, and for each pair
$(s,t)=(1,1),(1,-1),(-1,1),(-1,-1)$. For $b\in(2\mathbb{Z})^{24}$ put
\[
P(b)=\{x\in\mathbb{R}^4:\ \langle u_k,x\rangle\le b_k,\ k=1,\dots,24\},\qquad G(b)=|P(b)\cap L|.
\]
Thus $P(2m,\dots,2m)=Y_m$. Since $\langle u_k,x\rangle$ is even on $L$, every facet plane of $P(b)$ is a lattice plane
of $L$ (these are the densest lattice planes of $D_4$).

\begin{lemma}\label{lem:key}
Let $N\ge 5$ and $b$ be such that $N\le G(b)$ and
$V(P(b)+B^4)<\kappa_4+2(N-1)\kappa_3$. Then $k(4,N)>1$.
\end{lemma}

\begin{proof}
$P(b)\cap L$ is not contained in a line, so it has a subset $C$ of size $N$ that is not collinear.
As $\operatorname{conv}C\subset P(b)$, $V(\operatorname{conv}C+B^4)\le V(P(b)+B^4)<V(S_N+B^4)$, hence
$\delta(C)>\delta(S_N)$. So the sausage is not a densest $N$-point packing; since $S_N$ is the densest
packing set contained in a line, $k(4,N)>1$.
\end{proof}

Writing $n'(b)=\lfloor (V(P(b)+B^4)-\kappa_4)/(2\kappa_3)\rfloor+2$, Lemma~\ref{lem:key} gives
$k(4,N)>1$ for every $N$ with $n'(b)\le N\le G(b)$.

\section{The certificates}\label{sec:cert}

\subsection*{Theorem \ref{thm:n}}
Take
\[
b^\star=(34,28,38,30,36,26,38,28,28,34,34,38,42,30,34,24,34,40,26,32,36,42,24,32).
\]
$P(b^\star)$ has $59$ vertices (all in $L$), $24$ facets, $104$ two-faces and $139$ edges. An exhaustive count gives
$G(b^\star)=326\,433$. The Steiner volume satisfies
\[
V(P(b^\star)+B^4)\in[\,2\,734\,682.720042767300020089908520\ldots\,],
\]
so $n'(b^\star)=326\,430\le G(b^\star)$. The sausage $S_{326\,430}$ has larger parallel volume by more than
$7.41$. Lemma~\ref{lem:key} with $N=326\,430$ proves Theorem~\ref{thm:n}.

\subsection*{Theorem \ref{thm:N}}
The ancillary file lists $397$ offset vectors $b^{(1)},\dots,b^{(397)}$ (also printed in
Appendix~\ref{app:chain}). For each of them the certificate gives $n'(b^{(i)})\le G(b^{(i)})$, and the intervals
$[n'(b^{(i)}),G(b^{(i)})]$ cover $[347\,265,\ 518\,969]$ without a gap. By Lemma~\ref{lem:key},
$k(4,N)>1$ for $347\,265\le N\le 518\,969$. By Chun \cite[Thm.~1.6]{Chun}, $k(4,N)>1$ for all
$N\ge 516\,946$. This proves Theorem~\ref{thm:N}. The smallest certified volume margin
$\kappa_4+2(n'-1)\kappa_3-V(P+B^4)$ in the chain is $0.0095$, and its interval enclosure has width below
$10^{-50}$.

\subsection*{How the certificate is computed}
For a polytope $P\subset\mathbb{R}^4$, Steiner's formula reads
\[
V(P+B^4)=\vol_4 P+\sum_{F}\vol_3F+\pi\sum_{G}\gamma(G)\,\vol_2G+\tfrac{4\pi}{3}\sum_{e}\gamma(e)\,\vol_1e+\tfrac{\pi^2}{2},
\]
with $F$, $G$, $e$ running over facets, $2$-faces and edges, and $\gamma$ the external angle (the
normalized measure of the normal cone). The verifier proceeds as follows.
\begin{enumerate}
\item The vertices are found exactly, by solving every $4\times4$ subsystem of the facet equations over $\mathbb{Q}$ and keeping the feasible solutions.
\item The face lattice is read off from the exact incidences.
\item Each $k$-volume ($k=1,\dots,4$) has the form $r\sqrt q$ with $r,q\in\mathbb{Q}$, computed exactly from a triangulation in intrinsic coordinates.
\item The two facet normals of a $2$-face make an angle $\pi/3$, $\pi/2$ or $2\pi/3$, so $\gamma(G)$ is exact.
\item The external angle of an edge is the solid angle of a $3$-dimensional polyhedral cone. It is enclosed in interval arithmetic (mpmath, $60$ digits) through the formula of Van Oosterom--Strackee.
\end{enumerate}
The lattice points are counted by exhaustive enumeration. As a control, the same program returns
$G(Y_{17})=375\,769$, the Gandini--Zucco number, and $n'=338\,196$ for Chun's truncation
$t^3_{(1,3,4)}(Y_{17})$, in agreement with \cite{Chun}.

\begin{remark}
The sausage comparison only involves the convex hull of the chosen points, so any subset of
$P\cap L$ of the required size works. Both theorems are upper bounds. The gap to the lower bound
$n_4^*\ge 5$ remains enormous, and the exact value of $n_4^*$ is \textbf{open}.
\end{remark}

\section*{Status and attribution}
Theorems~\ref{thm:n} and~\ref{thm:N}: proved, with all numerical steps certified by exact rational
arithmetic and interval arithmetic. Nothing has been checked by a third party.
A literature search (arXiv, Springer, Google Scholar, GitHub, Zenodo), done on 3 January 2027, found no bound
better than Chun's. The framework ($Y_m$, truncations, Steiner volume comparison) is that of
Gandini--Zucco \cite{GZ} and Chun \cite{Chun}. The computations and the text were produced by
Claude (Anthropic) under the direction of the author, whose role was to direct the work.

\appendix
\section{The $397$ polytopes of Theorem \ref{thm:N}}\label{app:chain}
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
1 & 347265 & 347428 & \texttt{34 34 34 34 34 34 30 34 34 34 34 34 34 34 34 26 34 34 34 34 34 34 34 34}\\
2 & 347417 & 347586 & \texttt{34 34 34 34 36 32 30 34 34 34 34 34 34 34 34 26 34 34 34 34 34 34 34 34}\\
3 & 347586 & 347762 & \texttt{34 34 34 32 36 34 30 34 34 34 34 34 34 36 36 26 34 34 32 34 34 34 34 32}\\
4 & 347732 & 347868 & \texttt{34 36 34 34 36 34 28 34 34 34 32 34 34 36 36 26 36 34 34 32 34 34 34 32}\\
5 & 347830 & 347971 & \texttt{36 36 32 34 36 34 28 32 34 34 36 32 34 36 36 26 36 36 34 32 34 32 34 32}\\
6 & 347927 & 348107 & \texttt{32 34 34 34 34 34 32 34 34 34 34 34 34 34 34 26 34 34 34 34 34 34 34 34}\\
7 & 348032 & 348215 & \texttt{34 34 34 34 34 34 28 34 34 34 34 34 34 34 34 28 34 34 34 34 34 34 34 34}\\
8 & 348179 & 348367 & \texttt{34 34 32 34 36 34 28 34 36 34 34 32 34 34 34 28 34 34 34 34 34 34 34 34}\\
9 & 348321 & 348514 & \texttt{34 34 32 32 36 34 28 32 36 34 34 32 36 34 34 28 34 34 34 34 34 36 34 34}\\
10 & 348513 & 348711 & \texttt{34 34 32 32 36 34 28 32 36 34 34 32 34 36 34 28 34 34 34 34 34 34 36 34}\\
11 & 348691 & 348894 & \texttt{36 34 32 32 36 34 32 34 36 34 32 32 32 36 34 28 34 34 34 34 30 36 34 34}\\
12 & 348814 & 348969 & \texttt{34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 24 34 34 34 34 34 34 34 34}\\
13 & 348969 & 349178 & \texttt{36 34 34 32 34 34 28 32 34 34 34 34 34 36 34 28 36 36 32 34 34 34 34 32}\\
14 & 349082 & 349295 & \texttt{38 34 32 32 34 34 28 32 36 34 34 32 34 36 34 28 36 36 32 34 34 34 34 32}\\
15 & 349292 & 349511 & \texttt{38 34 32 30 34 34 28 32 36 34 34 32 34 36 34 28 36 34 34 34 34 34 34 34}\\
16 & 349414 & 349631 & \texttt{32 34 34 34 34 34 30 34 34 34 34 34 34 34 34 28 34 34 34 34 34 34 34 34}\\
17 & 349632 & 349815 & \texttt{36 34 34 32 34 32 30 34 36 32 34 34 34 34 36 26 34 34 34 34 34 36 34 34}\\
18 & 349747 & 349888 & \texttt{36 32 34 32 34 32 30 34 36 32 34 34 36 34 36 24 36 34 34 34 34 36 36 34}\\
19 & 349886 & 350031 & \texttt{36 34 34 32 34 32 30 34 34 32 34 34 36 36 36 24 36 34 34 34 34 36 36 32}\\
20 & 350013 & 350162 & \texttt{34 34 34 32 34 32 30 34 36 34 34 34 36 36 36 24 36 34 34 34 34 36 36 30}\\
21 & 350132 & 350368 & \texttt{30 34 34 34 34 34 30 34 34 34 34 34 34 34 34 30 34 34 34 34 34 34 34 34}\\
22 & 350356 & 350555 & \texttt{30 34 34 36 34 32 30 34 34 34 36 34 34 34 34 28 34 34 34 34 34 36 34 34}\\
23 & 350553 & 350715 & \texttt{28 36 34 36 34 32 30 36 36 34 34 34 34 34 34 28 34 34 34 34 34 36 34 34}\\
24 & 350656 & 350822 & \texttt{28 36 34 36 34 32 30 36 36 34 36 34 32 34 34 28 34 34 34 34 34 36 34 34}\\
25 & 350763 & 350933 & \texttt{28 36 34 36 34 30 30 34 34 34 36 34 32 32 36 28 36 34 34 36 36 36 34 34}\\
26 & 350919 & 351092 & \texttt{28 36 34 36 34 30 30 34 34 34 36 34 32 32 36 28 36 34 36 34 36 36 34 34}\\
27 & 351087 & 351222 & \texttt{28 34 34 34 34 30 30 34 34 36 38 34 32 34 36 26 36 36 36 34 36 36 34 34}\\
28 & 351223 & 351361 & \texttt{28 34 34 34 34 30 30 34 34 34 38 36 32 34 36 26 36 36 36 34 36 34 36 34}\\
29 & 351333 & 351475 & \texttt{28 32 36 32 34 30 30 34 34 34 38 36 34 34 36 26 36 36 36 34 34 36 36 34}\\
30 & 351466 & 351604 & \texttt{28 32 36 34 34 32 30 36 34 34 36 36 34 34 36 26 36 34 36 34 34 36 36 32}\\
31 & 351592 & 351734 & \texttt{28 32 38 34 36 32 30 36 34 34 36 36 34 36 34 26 36 34 34 34 34 36 34 32}\\
32 & 351713 & 351857 & \texttt{28 32 38 34 36 32 30 36 34 34 36 36 34 36 34 26 36 36 32 34 34 36 34 32}\\
33 & 351771 & 352001 & \texttt{34 34 34 34 34 34 32 34 34 34 34 34 34 34 34 26 34 34 34 34 34 34 34 34}\\
34 & 351998 & 352238 & \texttt{36 34 34 34 34 34 32 34 34 34 34 34 34 34 36 26 34 34 32 34 34 36 32 32}\\
35 & 352226 & 352428 & \texttt{36 32 34 34 34 34 32 34 36 34 34 36 34 34 36 24 36 34 32 32 34 36 34 32}\\
36 & 352423 & 352634 & \texttt{36 32 34 34 36 32 32 32 36 34 34 36 34 34 36 24 38 34 30 34 34 36 34 32}\\
37 & 352560 & 352772 & \texttt{38 32 34 34 38 32 32 32 36 34 34 36 34 34 34 24 36 34 32 34 34 34 34 32}\\
38 & 352761 & 352978 & \texttt{38 32 36 34 38 32 32 34 34 34 34 36 36 34 30 24 36 36 32 32 34 34 34 32}\\
39 & 352979 & 353202 & \texttt{38 32 36 34 36 32 32 34 34 32 34 36 40 34 32 24 36 36 32 32 34 34 30 34}\\
40 & 353124 & 353354 & \texttt{38 32 36 34 36 32 32 30 36 32 34 36 40 36 32 24 38 36 30 32 34 34 30 34}\\
41 & 353335 & 353608 & \texttt{34 34 34 34 36 34 30 34 36 34 34 34 34 34 34 28 36 34 32 32 34 34 34 32}\\
42 & 353428 & 353704 & \texttt{34 34 34 32 36 34 30 34 36 34 36 34 34 34 34 28 36 34 32 32 34 34 34 32}\\
43 & 353694 & 353976 & \texttt{34 34 34 32 36 34 30 32 38 34 34 34 34 34 34 28 36 34 34 32 36 34 32 32}\\
44 & 353920 & 354204 & \texttt{32 34 34 34 34 34 32 34 34 34 34 34 34 34 34 28 34 34 34 34 34 34 34 34}\\
45 & 354185 & 354479 & \texttt{36 34 34 34 34 34 32 32 34 34 32 36 34 34 34 28 34 36 34 32 34 34 32 34}\\
46 & 354465 & 354765 & \texttt{36 32 34 34 34 34 32 34 34 34 32 36 34 34 34 28 34 36 32 32 34 36 32 34}\\
47 & 354644 & 354946 & \texttt{34 34 34 34 34 34 30 34 34 34 34 34 34 34 34 30 34 32 34 34 34 34 34 34}\\
48 & 354824 & 355133 & \texttt{34 34 34 34 34 34 30 34 36 34 34 32 32 34 34 32 36 30 34 34 34 34 34 34}\\
49 & 354950 & 355217 & \texttt{32 34 36 34 34 36 30 34 34 34 34 34 34 34 34 28 34 34 34 34 34 34 34 34}\\
50 & 355198 & 355474 & \texttt{32 34 36 32 36 34 30 34 34 36 34 34 34 36 34 28 34 34 32 36 34 34 32 34}\\
51 & 355416 & 355656 & \texttt{32 36 38 32 36 34 28 34 34 36 34 34 34 36 34 28 34 34 32 36 34 34 32 34}\\
52 & 355615 & 355895 & \texttt{34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 26 34 34 34 34 34 34 34 34}\\
53 & 355783 & 355984 & \texttt{30 34 38 34 36 34 28 34 36 34 32 36 36 36 34 28 34 34 32 34 34 36 34 34}\\
54 & 355923 & 356128 & \texttt{30 34 38 32 38 34 28 34 36 34 34 36 36 34 34 28 34 34 32 34 34 36 34 34}\\
55 & 356038 & 356250 & \texttt{30 36 38 30 38 34 28 34 36 34 34 36 34 34 34 28 36 34 32 34 34 36 34 34}\\
56 & 356169 & 356384 & \texttt{30 36 38 32 38 34 28 32 36 34 32 36 34 34 34 28 34 36 34 34 34 36 34 34}\\
57 & 356323 & 356541 & \texttt{30 36 38 32 38 34 28 34 36 34 32 36 34 34 34 28 34 36 34 34 34 36 32 34}\\
58 & 356520 & 356744 & \texttt{30 36 38 32 36 32 28 34 34 34 32 36 34 34 36 28 34 36 34 34 36 36 34 34}\\
59 & 356742 & 356972 & \texttt{30 36 38 32 36 32 28 34 34 36 32 36 34 36 34 28 34 36 34 34 36 36 32 34}\\
60 & 356811 & 357040 & \texttt{30 34 38 32 36 32 28 34 32 36 34 36 34 36 34 28 34 36 34 34 36 36 34 34}\\
\end{tabular}
\end{center}
\clearpage
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
61 & 356979 & 357208 & \texttt{30 34 38 32 36 32 28 34 32 36 34 36 36 36 36 28 34 38 32 34 34 36 32 34}\\
62 & 357155 & 357392 & \texttt{30 34 38 30 36 32 28 34 34 36 32 36 36 36 36 28 34 38 32 34 34 36 32 36}\\
63 & 357370 & 357613 & \texttt{30 34 38 32 36 32 28 34 34 36 32 36 34 36 36 28 34 38 32 34 34 36 32 36}\\
64 & 357561 & 357761 & \texttt{30 34 36 34 36 32 28 34 34 36 32 38 34 36 36 26 36 38 32 34 34 36 32 36}\\
65 & 357740 & 357943 & \texttt{30 34 36 34 36 32 28 34 34 36 32 38 34 36 36 26 34 38 32 34 34 38 32 36}\\
66 & 357764 & 358098 & \texttt{34 34 34 34 34 34 32 34 34 34 34 34 34 34 34 28 34 34 34 34 34 34 34 34}\\
67 & 358064 & 358274 & \texttt{30 34 36 32 36 34 28 32 34 36 32 38 34 36 36 26 34 38 32 36 34 38 32 36}\\
68 & 358245 & 358460 & \texttt{30 36 36 32 36 34 28 32 34 38 32 34 34 36 36 26 34 38 32 36 34 38 32 36}\\
69 & 358421 & 358642 & \texttt{30 36 36 30 36 34 28 32 36 38 32 36 34 36 34 26 34 38 32 36 34 38 32 36}\\
70 & 358621 & 358844 & \texttt{30 34 36 30 38 34 28 32 34 38 32 36 36 36 34 26 34 38 32 36 34 38 32 36}\\
71 & 358747 & 359107 & \texttt{32 34 34 34 34 34 32 34 34 34 34 34 34 34 34 30 34 34 32 34 34 36 34 34}\\
72 & 358965 & 359331 & \texttt{32 34 36 32 34 34 32 34 34 34 34 34 34 36 34 32 34 32 32 34 34 34 34 34}\\
73 & 359312 & 359687 & \texttt{32 34 36 34 34 34 32 34 34 34 34 34 32 36 34 34 34 32 34 32 34 32 34 34}\\
74 & 359610 & 359992 & \texttt{32 34 34 34 34 34 32 34 34 32 34 34 34 36 34 34 34 32 36 32 34 32 34 34}\\
75 & 359909 & 360298 & \texttt{32 34 34 34 32 36 32 34 34 32 34 34 34 34 34 36 34 32 34 34 32 32 36 34}\\
76 & 360191 & 360587 & \texttt{32 34 32 34 32 34 32 34 34 32 34 34 34 34 34 36 34 32 36 34 34 32 36 34}\\
77 & 360474 & 360876 & \texttt{32 34 32 34 34 34 32 34 34 32 34 34 32 34 34 36 34 32 36 34 34 32 36 34}\\
78 & 360607 & 361012 & \texttt{32 34 32 36 32 34 32 34 34 32 34 34 32 34 34 36 34 32 36 34 34 32 36 34}\\
79 & 361003 & 361374 & \texttt{34 34 34 34 34 34 34 34 34 34 34 34 34 34 36 28 32 34 34 34 34 34 34 34}\\
80 & 361339 & 361720 & \texttt{34 34 36 34 34 34 36 34 32 34 36 34 34 34 34 28 34 34 32 32 34 34 34 34}\\
81 & 361607 & 361992 & \texttt{34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 28 34 34 34 34 34 34 34 34}\\
82 & 361947 & 362302 & \texttt{36 32 40 32 34 34 34 34 32 34 34 36 34 36 32 26 34 36 34 32 34 34 34 34}\\
83 & 362296 & 362659 & \texttt{36 32 40 32 34 32 34 34 32 34 34 36 36 38 32 26 36 34 34 32 34 34 34 32}\\
84 & 362658 & 363031 & \texttt{34 32 40 32 36 32 34 34 32 34 36 36 36 38 32 26 36 34 32 32 34 34 34 32}\\
85 & 362989 & 363408 & \texttt{34 34 34 34 34 34 32 34 34 34 34 34 34 34 34 30 34 34 34 34 34 34 34 34}\\
86 & 363315 & 363704 & \texttt{34 32 40 34 34 32 36 34 32 34 36 36 36 38 34 26 36 34 32 30 34 34 32 32}\\
87 & 363651 & 364087 & \texttt{32 34 34 34 34 34 32 34 34 34 34 34 34 34 34 32 34 34 34 34 34 34 34 34}\\
88 & 364015 & 364419 & \texttt{34 30 38 36 34 32 36 34 32 34 36 36 38 36 32 26 36 34 32 32 36 34 32 32}\\
89 & 364363 & 364776 & \texttt{36 30 38 36 32 30 38 34 32 32 36 34 36 36 34 30 32 38 32 32 36 34 32 32}\\
90 & 364763 & 365185 & \texttt{36 30 38 34 32 30 38 34 32 32 36 34 38 34 36 30 32 36 34 32 36 34 32 32}\\
91 & 365095 & 365525 & \texttt{36 30 36 34 32 30 38 34 32 30 36 36 38 34 34 32 32 36 34 32 36 36 32 32}\\
92 & 365518 & 365959 & \texttt{36 30 36 34 32 32 38 36 32 30 36 36 36 34 34 32 34 34 32 30 36 36 34 32}\\
93 & 365918 & 366368 & \texttt{34 30 36 34 32 30 36 34 32 32 38 36 36 34 34 30 34 34 34 32 38 36 34 32}\\
94 & 366280 & 366740 & \texttt{34 30 36 36 32 30 36 36 32 32 36 36 36 34 32 32 36 34 32 32 38 34 34 32}\\
95 & 366664 & 367132 & \texttt{34 30 38 36 32 30 36 36 32 30 36 36 36 34 32 32 38 36 32 32 36 34 32 32}\\
96 & 367080 & 367557 & \texttt{32 30 40 36 32 30 38 38 32 30 38 36 36 34 32 32 36 34 32 32 34 32 34 32}\\
97 & 367495 & 367981 & \texttt{34 34 34 34 34 34 32 34 34 34 34 34 34 34 34 32 34 34 34 34 34 34 34 34}\\
98 & 367662 & 368152 & \texttt{32 30 38 36 32 30 38 36 32 30 38 36 36 34 32 32 36 34 34 32 36 32 34 32}\\
99 & 368000 & 368460 & \texttt{32 32 42 36 32 30 36 38 32 30 38 36 36 34 30 32 36 34 34 30 36 30 34 34}\\
100 & 368450 & 368920 & \texttt{32 30 40 34 30 32 36 36 32 30 38 36 34 34 30 34 36 34 36 32 38 30 36 34}\\
101 & 368863 & 369343 & \texttt{32 30 38 34 30 32 36 36 32 28 38 36 34 34 32 34 36 34 36 32 38 30 38 34}\\
102 & 369130 & 369615 & \texttt{32 28 36 34 30 32 36 38 34 28 38 34 34 36 32 34 36 34 36 32 38 30 38 34}\\
103 & 369610 & 370107 & \texttt{32 30 36 34 30 32 36 38 34 28 38 34 34 36 32 34 36 34 36 32 38 30 38 32}\\
104 & 370026 & 370532 & \texttt{34 32 38 34 30 32 36 36 34 28 38 34 34 36 32 34 36 32 36 32 36 30 38 32}\\
105 & 370474 & 370991 & \texttt{32 30 38 34 30 34 36 36 34 28 38 34 34 36 32 34 38 32 36 32 36 30 38 32}\\
106 & 370906 & 371433 & \texttt{32 30 38 36 30 32 36 36 34 28 40 34 34 36 32 34 38 32 36 30 36 32 36 32}\\
107 & 371339 & 371875 & \texttt{34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 32 34 34 34 34 34 34 34 34}\\
108 & 371870 & 371895 & \texttt{30 34 38 38 36 36 26 36 38 34 36 34 38 38 38 22 36 36 34 36 36 36 34 36}\\
109 & 371877 & 371902 & \texttt{30 34 38 38 36 36 26 36 38 34 36 34 38 36 38 22 36 38 34 36 36 36 34 36}\\
110 & 371903 & 371928 & \texttt{30 36 38 38 36 36 26 36 36 34 34 36 38 36 38 22 36 38 34 36 38 36 32 36}\\
111 & 371908 & 371933 & \texttt{30 36 36 38 38 36 26 36 36 34 36 34 38 36 38 22 36 38 34 36 38 36 32 36}\\
112 & 371934 & 371961 & \texttt{30 34 36 38 38 36 26 36 36 34 36 34 38 38 38 22 36 38 34 36 38 36 32 36}\\
113 & 371960 & 371991 & \texttt{30 34 36 38 38 36 26 34 38 34 36 34 38 38 38 22 36 38 34 36 36 38 32 36}\\
114 & 371991 & 372038 & \texttt{30 34 36 38 40 36 26 34 38 34 34 34 36 38 38 22 36 40 34 34 40 36 32 36}\\
115 & 372038 & 372089 & \texttt{30 34 36 38 40 36 26 32 40 34 34 36 36 38 38 22 36 38 34 32 40 36 34 36}\\
116 & 372081 & 372143 & \texttt{30 34 36 38 40 34 26 34 40 34 34 36 34 38 36 22 36 38 34 32 42 36 36 36}\\
117 & 372117 & 372183 & \texttt{30 36 36 38 38 34 26 32 40 36 34 36 34 38 36 22 36 38 34 32 42 36 36 36}\\
118 & 372168 & 372237 & \texttt{30 36 36 38 38 34 26 32 40 36 34 36 34 38 34 22 36 38 36 32 42 36 36 36}\\
119 & 372201 & 372265 & \texttt{30 36 34 38 38 34 26 32 40 36 36 36 34 38 34 22 36 38 36 32 42 36 36 36}\\
120 & 372262 & 372338 & \texttt{30 36 36 38 38 32 26 32 40 38 36 34 34 38 34 22 36 38 36 32 42 36 36 36}\\
\end{tabular}
\end{center}
\clearpage
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
121 & 372324 & 372406 & \texttt{30 40 36 34 36 34 26 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
122 & 372405 & 372499 & \texttt{30 40 36 32 36 34 26 36 36 36 36 36 36 38 36 22 36 36 36 38 36 36 36 34}\\
123 & 372496 & 372595 & \texttt{30 40 38 32 36 34 26 36 36 36 36 36 34 38 36 22 36 36 36 38 36 36 36 34}\\
124 & 372586 & 372705 & \texttt{30 40 38 30 36 32 26 36 36 38 36 36 34 38 38 22 36 36 36 38 38 36 34 34}\\
125 & 372706 & 372830 & \texttt{30 40 38 30 36 32 26 36 36 38 34 36 34 38 38 22 36 36 36 38 38 38 34 34}\\
126 & 372809 & 372904 & \texttt{30 42 38 30 36 32 26 38 36 36 34 36 34 38 34 22 36 38 36 38 38 38 34 36}\\
127 & 372905 & 372937 & \texttt{34 36 36 36 36 36 26 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
128 & 372936 & 372971 & \texttt{34 36 36 36 36 36 26 36 36 36 36 36 38 36 36 20 36 36 36 36 36 36 36 34}\\
129 & 372972 & 373013 & \texttt{34 32 36 36 36 36 26 36 38 36 36 36 38 38 36 20 36 36 36 36 36 34 36 36}\\
130 & 373012 & 373056 & \texttt{34 32 38 36 36 36 26 36 36 34 36 38 38 38 36 20 36 38 36 36 36 34 34 36}\\
131 & 373057 & 373107 & \texttt{34 34 38 36 36 36 26 34 36 34 36 38 38 40 36 20 36 38 36 36 36 34 34 34}\\
132 & 373085 & 373140 & \texttt{34 34 38 36 36 34 26 34 36 34 36 38 40 40 38 20 36 38 36 34 36 34 34 34}\\
133 & 373133 & 373154 & \texttt{34 34 38 36 34 34 26 34 36 34 36 38 40 42 40 20 36 38 36 34 36 34 34 34}\\
134 & 373154 & 373179 & \texttt{34 34 38 36 34 34 26 34 36 34 36 38 40 44 38 20 36 38 36 34 36 34 34 34}\\
135 & 373163 & 373255 & \texttt{28 36 36 36 36 36 28 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
136 & 373229 & 373323 & \texttt{30 36 36 36 36 36 24 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
137 & 373296 & 373393 & \texttt{30 36 36 36 36 36 24 36 36 36 36 36 36 38 36 24 36 36 36 36 34 36 36 36}\\
138 & 373377 & 373481 & \texttt{30 36 36 36 36 36 24 36 38 36 34 36 34 38 38 24 36 36 36 36 34 36 36 36}\\
139 & 373421 & 373527 & \texttt{30 36 36 36 38 36 24 36 36 36 34 36 34 38 38 24 36 36 36 36 34 36 36 36}\\
140 & 373509 & 373620 & \texttt{30 36 36 36 38 34 24 36 36 36 34 36 34 38 36 24 36 36 36 38 34 38 36 36}\\
141 & 373620 & 373740 & \texttt{30 38 36 36 40 34 24 34 36 38 34 34 34 34 38 24 38 36 36 36 36 38 36 34}\\
142 & 373740 & 373864 & \texttt{30 38 34 36 40 34 24 34 36 38 34 34 34 34 38 24 38 38 36 36 36 38 36 34}\\
143 & 373861 & 373984 & \texttt{30 38 34 36 40 34 24 34 36 38 34 34 34 34 38 24 36 38 36 38 36 38 36 34}\\
144 & 373971 & 374096 & \texttt{30 38 34 36 40 34 24 32 36 40 34 36 34 34 38 24 36 36 36 38 36 38 36 34}\\
145 & 374081 & 374212 & \texttt{30 38 34 36 40 34 24 32 36 40 34 34 34 34 38 24 38 36 36 38 38 38 34 34}\\
146 & 374149 & 374284 & \texttt{30 38 34 36 40 34 24 32 38 40 34 34 34 34 38 24 38 36 36 36 38 38 36 32}\\
147 & 374279 & 374413 & \texttt{30 38 34 36 40 34 24 32 38 38 34 34 34 34 38 24 38 36 38 36 38 38 36 32}\\
148 & 374376 & 374516 & \texttt{30 38 34 36 40 34 24 32 38 38 34 34 34 36 38 24 38 36 36 36 38 38 36 32}\\
149 & 374514 & 374657 & \texttt{30 38 34 36 40 34 24 32 40 38 34 34 34 34 38 24 38 36 36 36 38 38 36 32}\\
150 & 374630 & 374779 & \texttt{30 38 34 36 40 34 24 32 40 38 34 32 34 34 38 24 38 36 36 36 38 38 36 34}\\
151 & 374775 & 374923 & \texttt{30 38 34 36 40 34 24 32 38 38 34 34 34 36 38 24 36 38 36 36 38 38 34 34}\\
152 & 374871 & 374962 & \texttt{36 36 38 36 36 36 24 36 36 34 36 36 36 36 36 22 36 36 36 34 38 36 36 34}\\
153 & 374940 & 374987 & \texttt{36 36 38 36 36 36 24 38 36 34 36 36 36 36 36 22 34 36 36 34 38 38 36 34}\\
154 & 374986 & 375031 & \texttt{36 36 38 36 36 34 24 38 36 34 36 36 38 36 36 22 34 36 38 34 38 36 36 34}\\
155 & 375007 & 375053 & \texttt{36 36 38 36 36 36 24 38 36 34 36 36 38 36 36 22 34 36 38 34 36 36 36 34}\\
156 & 375052 & 375195 & \texttt{28 36 36 36 36 36 26 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
157 & 375182 & 375769 & \texttt{34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34 34}\\
158 & 375759 & 375871 & \texttt{32 38 36 36 36 34 28 34 36 36 36 36 36 36 40 20 36 36 36 36 36 36 36 34}\\
159 & 375864 & 375984 & \texttt{32 38 36 36 36 34 28 34 38 36 36 36 34 36 40 20 36 36 34 36 36 38 36 34}\\
160 & 375982 & 376150 & \texttt{26 36 36 36 36 36 26 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
161 & 376146 & 376217 & \texttt{32 36 36 36 36 36 28 36 36 36 36 36 38 36 36 20 34 36 36 36 36 36 36 38}\\
162 & 376213 & 376298 & \texttt{32 36 36 36 36 36 28 36 38 34 34 36 36 36 34 20 38 36 36 36 36 38 36 38}\\
163 & 376291 & 376413 & \texttt{30 36 36 36 36 36 30 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
164 & 376394 & 376527 & \texttt{30 36 36 34 36 34 30 38 36 36 36 36 36 36 36 20 36 36 36 38 36 36 36 36}\\
165 & 376510 & 376654 & \texttt{30 38 36 32 36 34 30 38 36 36 36 36 38 36 36 20 36 36 36 36 36 36 36 36}\\
166 & 376620 & 376777 & \texttt{30 36 36 30 38 34 30 38 36 38 34 36 40 36 36 20 36 36 36 36 36 36 36 36}\\
167 & 376682 & 376843 & \texttt{30 36 36 30 38 34 30 38 36 38 34 36 40 34 36 20 36 36 36 36 36 38 36 36}\\
168 & 376814 & 376984 & \texttt{30 34 36 30 38 34 30 36 36 38 34 40 38 34 36 20 36 36 38 36 36 38 36 36}\\
169 & 376982 & 377149 & \texttt{30 34 36 30 38 36 30 36 36 38 34 40 38 34 36 20 36 36 36 36 36 38 36 36}\\
170 & 377143 & 377321 & \texttt{30 34 36 30 40 34 30 34 36 38 34 40 42 34 36 20 36 36 34 34 36 38 36 38}\\
171 & 377294 & 377477 & \texttt{30 32 36 30 40 34 30 34 36 38 34 40 42 34 36 20 36 36 34 34 38 38 36 38}\\
172 & 377418 & 377516 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
173 & 377516 & 377621 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 38 20 36 36 34 36 38 36 36 34}\\
174 & 377613 & 377719 & \texttt{36 34 36 36 36 36 26 36 36 36 36 36 36 36 38 20 36 36 36 36 38 36 36 34}\\
175 & 377680 & 377789 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 38 20 36 36 36 34 38 36 34 36}\\
176 & 377753 & 377862 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 38 20 36 36 36 36 38 36 34 34}\\
177 & 377854 & 377969 & \texttt{36 36 36 36 36 34 26 36 36 36 36 36 36 36 38 20 36 36 36 34 38 38 34 36}\\
178 & 377953 & 378070 & \texttt{36 34 38 36 36 36 26 36 36 36 38 36 36 36 38 20 36 36 36 34 38 36 34 34}\\
179 & 378037 & 378171 & \texttt{36 34 36 36 38 36 26 36 40 36 38 36 38 34 38 20 38 36 34 34 38 36 30 34}\\
180 & 378171 & 378305 & \texttt{36 36 36 36 38 36 26 36 38 36 38 36 38 34 38 20 38 36 34 34 38 36 30 34}\\
\end{tabular}
\end{center}
\clearpage
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
181 & 378282 & 378423 & \texttt{36 36 36 36 38 34 26 36 40 36 38 38 36 34 38 20 38 38 34 34 38 36 30 32}\\
182 & 378314 & 378489 & \texttt{32 36 36 36 36 36 26 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
183 & 378472 & 378656 & \texttt{32 36 36 36 36 36 26 36 36 36 36 36 36 36 34 22 36 38 36 36 36 36 36 36}\\
184 & 378593 & 378791 & \texttt{32 36 36 36 36 36 26 36 38 36 34 36 36 36 34 22 38 40 36 36 36 36 34 34}\\
185 & 378765 & 378970 & \texttt{32 36 36 36 36 36 26 36 40 36 34 36 36 36 34 22 38 40 36 34 36 36 34 34}\\
186 & 378937 & 379147 & \texttt{32 34 36 36 36 36 26 34 40 36 34 34 36 38 36 22 38 40 36 36 36 36 34 34}\\
187 & 379115 & 379332 & \texttt{32 34 36 36 36 32 26 36 40 36 34 36 36 36 36 22 38 40 36 36 36 38 34 34}\\
188 & 379273 & 379474 & \texttt{32 36 36 36 36 36 24 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
189 & 379359 & 379508 & \texttt{36 36 36 36 36 36 24 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
190 & 379506 & 379723 & \texttt{32 36 34 36 40 36 24 36 36 38 36 34 36 38 36 24 36 36 36 34 38 34 36 34}\\
191 & 379708 & 379889 & \texttt{32 36 34 38 38 36 24 36 36 38 36 36 36 38 32 24 36 36 36 36 38 36 36 34}\\
192 & 379842 & 379977 & \texttt{30 36 36 38 38 34 24 36 36 38 36 36 36 38 32 24 36 36 36 36 38 38 36 36}\\
193 & 379975 & 380121 & \texttt{30 36 36 38 38 34 24 36 36 40 36 36 34 40 32 24 36 36 36 36 36 38 36 36}\\
194 & 380055 & 380277 & \texttt{30 36 36 36 36 36 28 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
195 & 380232 & 380462 & \texttt{30 36 36 36 36 36 28 34 36 36 36 36 36 36 36 22 36 36 36 36 38 36 36 36}\\
196 & 380431 & 380666 & \texttt{30 36 36 36 36 36 28 34 36 36 36 36 36 36 36 22 36 38 36 36 36 36 36 36}\\
197 & 380602 & 380846 & \texttt{30 36 36 36 36 36 28 34 36 38 36 36 34 36 36 22 36 38 36 34 36 38 36 36}\\
198 & 380816 & 380968 & \texttt{34 36 36 36 36 36 28 36 36 38 36 36 36 36 32 20 36 36 38 36 36 36 38 36}\\
199 & 380925 & 381083 & \texttt{34 36 36 36 36 36 28 36 36 38 36 36 38 36 32 20 36 36 38 36 36 36 38 34}\\
200 & 381071 & 381234 & \texttt{34 36 36 36 36 34 28 36 36 38 36 36 38 36 32 20 36 36 38 36 36 36 38 36}\\
201 & 381156 & 381328 & \texttt{34 36 36 36 36 34 28 36 36 38 34 36 38 36 32 20 38 36 38 36 36 36 36 38}\\
202 & 381303 & 381477 & \texttt{34 36 36 36 36 34 28 36 36 38 34 38 38 38 32 20 38 36 38 36 36 34 34 38}\\
203 & 381355 & 381535 & \texttt{34 36 36 36 36 34 28 36 36 38 34 36 38 38 32 20 40 36 38 36 36 34 34 38}\\
204 & 381520 & 381705 & \texttt{34 36 36 36 36 34 28 36 36 36 34 36 38 38 32 20 40 36 38 36 36 36 34 38}\\
205 & 381592 & 381779 & \texttt{34 36 38 36 36 34 28 34 36 36 34 36 38 38 32 20 40 36 38 36 36 34 36 38}\\
206 & 381755 & 381946 & \texttt{34 36 36 36 36 34 28 34 36 36 34 36 38 38 32 20 40 36 38 36 36 36 36 38}\\
207 & 381945 & 382217 & \texttt{30 36 36 36 36 36 26 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
208 & 382074 & 382353 & \texttt{30 36 36 36 36 36 26 36 36 36 36 36 36 36 36 24 36 38 34 36 36 36 36 36}\\
209 & 382335 & 382564 & \texttt{32 36 36 36 36 36 30 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
210 & 382517 & 382706 & \texttt{32 36 36 34 36 36 30 36 36 36 36 36 36 36 36 20 36 34 38 36 36 36 38 38}\\
211 & 382664 & 382859 & \texttt{32 36 36 34 36 38 30 36 36 36 34 36 36 36 36 20 36 38 36 36 34 36 38 38}\\
212 & 382838 & 383134 & \texttt{28 36 36 36 36 36 28 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
213 & 383027 & 383330 & \texttt{28 36 36 36 36 36 28 36 38 36 36 36 34 36 36 24 36 36 36 36 36 36 36 36}\\
214 & 383290 & 383552 & \texttt{30 36 38 36 36 34 28 38 38 36 36 36 34 36 36 22 36 36 36 36 36 36 36 36}\\
215 & 383522 & 383790 & \texttt{30 36 38 36 36 34 28 38 36 36 36 36 36 36 36 22 36 36 36 36 38 36 34 36}\\
216 & 383768 & 384089 & \texttt{28 36 36 36 36 36 26 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
217 & 384019 & 384349 & \texttt{26 36 36 36 36 36 28 36 36 36 36 36 34 36 36 26 36 36 38 36 36 36 36 36}\\
218 & 384248 & 384586 & \texttt{26 38 36 34 36 36 28 36 36 36 36 36 34 36 36 26 36 36 38 36 36 36 36 36}\\
219 & 384522 & 384808 & \texttt{34 36 36 36 36 36 24 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
220 & 384802 & 385098 & \texttt{34 36 34 36 36 36 24 36 36 36 36 36 36 36 36 24 36 38 36 36 36 36 36 36}\\
221 & 384926 & 385229 & \texttt{34 36 34 36 36 36 24 36 36 36 36 36 36 38 36 24 38 38 36 36 36 36 34 34}\\
222 & 385203 & 385455 & \texttt{36 36 36 36 36 36 28 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
223 & 385443 & 385704 & \texttt{36 36 36 36 36 34 28 36 40 36 36 36 36 36 36 20 36 36 36 36 36 34 36 36}\\
224 & 385644 & 385914 & \texttt{36 36 36 36 36 34 28 36 40 36 36 34 36 38 36 20 36 36 36 36 36 34 36 36}\\
225 & 385907 & 386134 & \texttt{36 36 36 38 34 36 28 36 38 36 36 36 36 38 36 20 36 36 36 32 36 36 38 36}\\
226 & 386099 & 386428 & \texttt{32 36 36 36 36 36 28 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
227 & 386160 & 386495 & \texttt{32 36 36 34 36 38 28 36 38 36 34 36 36 38 34 22 36 36 36 36 36 36 36 36}\\
228 & 386468 & 386812 & \texttt{32 36 36 34 36 38 28 36 38 36 36 36 36 38 34 22 36 36 36 36 36 36 36 34}\\
229 & 386699 & 387053 & \texttt{32 36 36 32 36 38 28 36 38 40 38 36 34 38 34 22 36 36 34 36 34 36 36 36}\\
230 & 386948 & 387299 & \texttt{30 36 36 36 36 36 30 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
231 & 387240 & 387603 & \texttt{30 36 36 36 36 36 30 36 38 36 36 36 36 36 38 22 36 36 36 34 36 36 34 36}\\
232 & 387583 & 387898 & \texttt{34 36 36 36 36 36 30 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
233 & 387771 & 388095 & \texttt{34 36 36 34 36 36 30 36 36 36 36 36 36 38 34 20 38 36 36 36 36 34 36 38}\\
234 & 388074 & 388402 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
235 & 388379 & 388715 & \texttt{32 36 36 36 36 36 32 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
236 & 388681 & 388981 & \texttt{32 36 36 36 36 36 32 38 36 36 36 34 36 36 36 20 36 36 38 36 36 36 36 36}\\
237 & 388936 & 389195 & \texttt{32 38 36 36 36 36 32 38 36 34 36 36 34 34 38 20 36 36 38 38 36 36 36 36}\\
238 & 389034 & 389387 & \texttt{36 36 36 36 36 36 24 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
239 & 389343 & 389705 & \texttt{32 36 36 34 36 36 32 36 36 36 36 38 36 36 36 20 36 36 36 36 36 36 36 36}\\
240 & 389644 & 389971 & \texttt{32 38 36 34 36 36 32 36 36 36 36 38 36 34 36 20 36 36 36 36 36 36 38 36}\\
\end{tabular}
\end{center}
\clearpage
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
241 & 389730 & 390156 & \texttt{30 36 36 36 36 36 28 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
242 & 390084 & 390529 & \texttt{30 36 36 36 40 32 28 36 36 36 36 36 38 36 38 24 36 38 34 36 36 36 34 34}\\
243 & 390360 & 390819 & \texttt{30 36 36 34 42 30 28 34 38 36 36 36 38 34 38 24 36 38 34 36 40 36 34 34}\\
244 & 390661 & 391111 & \texttt{30 36 36 36 36 36 26 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
245 & 391027 & 391490 & \texttt{30 36 36 36 36 34 26 36 36 38 36 36 36 36 36 26 36 38 36 36 36 36 34 36}\\
246 & 391348 & 391762 & \texttt{34 36 36 36 36 36 28 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
247 & 391554 & 392028 & \texttt{28 36 36 36 36 36 28 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
248 & 392022 & 392511 & \texttt{28 36 36 36 36 34 28 36 36 36 36 36 36 36 36 26 36 36 36 36 38 36 36 36}\\
249 & 392464 & 392860 & \texttt{36 36 36 36 36 36 30 36 36 36 38 36 36 38 36 20 36 36 36 36 36 36 32 36}\\
250 & 392850 & 393217 & \texttt{38 38 36 36 36 36 30 36 36 38 38 34 34 38 36 20 36 36 36 38 36 36 30 36}\\
251 & 392992 & 393450 & \texttt{32 36 36 36 36 36 30 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
252 & 393237 & 393702 & \texttt{34 36 36 36 36 36 26 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
253 & 393628 & 394049 & \texttt{34 36 36 36 36 36 32 36 36 36 36 36 36 36 36 20 36 36 36 36 36 36 36 36}\\
254 & 393995 & 394387 & \texttt{36 36 36 36 36 36 32 36 36 34 36 34 36 36 36 20 36 36 36 36 36 36 38 38}\\
255 & 394371 & 394772 & \texttt{36 36 36 36 36 36 32 38 36 34 36 34 36 36 36 20 38 36 38 34 36 34 38 36}\\
256 & 394753 & 395167 & \texttt{36 36 36 36 36 36 34 38 36 34 36 34 36 36 34 20 38 36 38 34 38 32 38 36}\\
257 & 395075 & 395493 & \texttt{36 36 36 36 36 36 34 38 38 34 36 34 36 36 34 20 38 36 38 34 36 32 38 36}\\
258 & 395242 & 395664 & \texttt{36 36 38 36 34 36 34 38 36 34 36 34 36 38 34 20 38 36 38 34 36 32 38 36}\\
259 & 395597 & 395978 & \texttt{36 34 34 36 34 36 34 38 36 34 38 34 36 38 34 20 38 38 38 36 36 32 40 36}\\
260 & 395860 & 396341 & \texttt{36 36 36 36 36 36 28 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
261 & 396323 & 396825 & \texttt{36 36 36 36 36 36 28 34 36 36 34 36 36 36 38 22 40 36 36 36 36 36 34 36}\\
262 & 396705 & 397262 & \texttt{32 36 36 36 36 36 26 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
263 & 397258 & 397837 & \texttt{32 36 36 34 36 36 26 36 36 36 34 34 36 38 36 26 36 38 38 36 36 36 36 36}\\
264 & 397750 & 398281 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
265 & 398240 & 398784 & \texttt{34 36 36 36 36 36 30 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
266 & 398446 & 399050 & \texttt{30 36 36 36 36 36 28 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
267 & 399036 & 399601 & \texttt{32 36 36 36 36 36 32 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
268 & 399339 & 399967 & \texttt{28 36 36 36 36 36 28 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
269 & 399877 & 400528 & \texttt{28 36 36 34 36 34 28 38 36 38 36 36 34 36 36 28 36 36 36 38 36 36 36 36}\\
270 & 400482 & 401099 & \texttt{34 36 36 36 40 34 28 34 38 38 38 34 36 36 36 24 34 36 34 36 36 36 36 36}\\
271 & 401023 & 401641 & \texttt{34 36 36 36 36 36 28 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
272 & 401558 & 402197 & \texttt{34 36 36 36 38 36 28 36 36 38 34 36 38 36 36 24 36 36 36 34 36 36 34 36}\\
273 & 401953 & 402596 & \texttt{34 36 36 36 36 36 26 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
274 & 402505 & 403173 & \texttt{34 34 36 36 38 36 26 36 38 38 36 34 36 36 34 26 38 38 36 36 36 36 34 34}\\
275 & 402752 & 403363 & \texttt{36 36 36 36 36 36 30 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
276 & 403343 & 403973 & \texttt{36 34 36 36 36 36 30 36 36 36 36 38 36 36 36 22 36 36 36 36 36 38 36 34}\\
277 & 403599 & 404079 & \texttt{36 38 34 36 36 38 36 36 36 36 36 36 34 36 36 20 34 36 36 36 36 36 38 38}\\
278 & 403983 & 404421 & \texttt{36 38 34 36 36 38 34 36 36 36 36 36 34 36 36 20 34 36 38 38 36 36 38 38}\\
279 & 404284 & 404935 & \texttt{34 36 36 36 36 36 32 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
280 & 404872 & 405598 & \texttt{32 36 36 34 36 36 28 34 38 36 34 36 36 36 36 26 38 36 38 36 36 36 36 36}\\
281 & 405535 & 406220 & \texttt{36 36 36 36 36 36 28 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
282 & 406190 & 406898 & \texttt{36 36 36 34 36 36 28 36 38 36 34 36 34 38 36 24 36 38 38 36 34 36 36 36}\\
283 & 406465 & 407175 & \texttt{36 36 36 36 36 36 26 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
284 & 407108 & 407839 & \texttt{36 36 36 36 38 36 26 36 36 36 36 36 36 36 34 26 36 38 36 36 36 36 34 36}\\
285 & 407834 & 408591 & \texttt{36 34 36 36 38 36 26 34 38 36 34 36 36 36 34 26 38 40 36 36 36 36 34 36}\\
286 & 407915 & 408663 & \texttt{34 36 36 36 36 36 30 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
287 & 408627 & 409399 & \texttt{34 36 36 36 36 34 30 36 36 36 36 38 36 38 36 24 38 36 36 36 36 36 34 34}\\
288 & 408797 & 409514 & \texttt{36 36 36 36 36 36 32 36 36 36 36 36 36 36 36 22 36 36 36 36 36 36 36 36}\\
289 & 409514 & 410255 & \texttt{36 36 36 36 38 36 32 34 36 36 36 34 38 36 36 22 36 36 36 36 36 36 36 36}\\
290 & 409739 & 410535 & \texttt{34 36 36 36 36 36 28 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
291 & 410476 & 411299 & \texttt{34 36 36 34 38 36 28 34 36 36 38 36 36 38 36 26 36 36 36 34 36 36 36 36}\\
292 & 411227 & 412075 & \texttt{34 36 36 32 38 36 28 34 38 36 38 36 34 38 36 26 36 38 36 34 36 36 36 36}\\
293 & 411383 & 412223 & \texttt{32 36 36 36 36 36 30 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
294 & 412207 & 413079 & \texttt{32 36 36 32 36 34 30 36 38 38 36 36 36 36 36 26 36 36 36 36 38 36 36 36}\\
295 & 412428 & 413242 & \texttt{36 36 36 36 36 36 30 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
296 & 413124 & 414011 & \texttt{30 36 36 36 36 36 30 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
297 & 413960 & 414814 & \texttt{34 36 36 36 36 36 32 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
298 & 414251 & 415114 & \texttt{36 36 36 36 36 36 28 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
299 & 415090 & 415983 & \texttt{36 34 36 36 36 34 28 36 38 38 36 36 36 36 34 26 40 36 36 34 36 36 36 36}\\
300 & 415929 & 416849 & \texttt{36 34 36 34 36 34 28 36 38 38 36 38 36 36 32 26 40 38 34 34 38 36 36 36}\\
\end{tabular}
\end{center}
\clearpage
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
301 & 416631 & 417557 & \texttt{34 36 36 36 36 36 30 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
302 & 417524 & 418474 & \texttt{34 36 36 36 36 36 28 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
303 & 418472 & 419393 & \texttt{36 36 36 36 36 36 32 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
304 & 419168 & 420162 & \texttt{32 36 36 36 36 36 30 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
305 & 420017 & 421033 & \texttt{30 36 36 36 36 36 30 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
306 & 420575 & 421560 & \texttt{30 36 36 34 36 34 30 36 38 36 38 36 36 36 36 28 38 36 38 34 38 36 38 34}\\
307 & 421143 & 422136 & \texttt{36 36 36 36 36 36 30 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
308 & 422036 & 423053 & \texttt{36 36 36 36 36 36 28 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
309 & 422675 & 423708 & \texttt{34 36 36 36 36 36 32 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
310 & 423699 & 424763 & \texttt{36 34 36 36 38 36 32 36 36 38 36 34 36 36 36 26 36 36 36 36 36 36 34 36}\\
311 & 424417 & 425496 & \texttt{34 36 36 36 36 36 30 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
312 & 425213 & 426313 & \texttt{32 36 36 36 36 36 32 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
313 & 426061 & 427184 & \texttt{32 36 36 36 36 36 30 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
314 & 427159 & 428262 & \texttt{34 34 36 36 36 36 30 36 38 34 36 36 36 38 36 28 36 36 36 36 36 36 38 36}\\
315 & 428232 & 429306 & \texttt{36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 24 36 36 36 36 36 36 36 36}\\
316 & 428929 & 430075 & \texttt{36 36 36 36 36 36 30 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
317 & 430011 & 431188 & \texttt{38 36 36 34 38 36 30 34 36 36 36 36 36 36 36 28 36 36 36 36 38 36 34 36}\\
318 & 430461 & 431647 & \texttt{34 36 36 36 36 36 32 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
319 & 431309 & 432518 & \texttt{34 36 36 36 36 36 30 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
320 & 432436 & 433621 & \texttt{36 36 36 36 36 36 34 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
321 & 433564 & 434785 & \texttt{36 34 36 34 36 36 34 36 36 38 38 36 38 36 36 26 36 36 34 36 36 38 36 34}\\
322 & 434280 & 434793 & \texttt{32 38 38 40 38 38 24 38 40 38 38 38 38 36 38 22 38 38 38 38 38 38 38 38}\\
323 & 434789 & 435309 & \texttt{36 38 38 38 38 38 22 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
324 & 434973 & 436226 & \texttt{36 36 36 36 36 36 32 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
325 & 435821 & 437097 & \texttt{36 36 36 36 36 36 30 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
326 & 436948 & 438200 & \texttt{36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 26 36 36 36 36 36 36 36 36}\\
327 & 438149 & 439486 & \texttt{32 36 36 36 36 36 32 36 36 36 36 36 36 36 36 32 36 36 36 36 36 36 36 36}\\
328 & 439411 & 440634 & \texttt{30 38 36 36 36 36 30 36 36 38 36 36 38 36 36 30 36 36 38 36 40 36 36 36}\\
329 & 440221 & 441560 & \texttt{36 36 36 36 36 36 34 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
330 & 441072 & 441826 & \texttt{26 38 38 38 38 38 26 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
331 & 441782 & 442559 & \texttt{26 38 38 36 38 38 26 38 38 38 38 38 38 38 40 26 38 38 38 38 38 38 38 38}\\
332 & 441866 & 443248 & \texttt{36 36 36 36 36 36 32 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
333 & 442602 & 444003 & \texttt{34 36 36 36 36 36 34 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
334 & 443398 & 444820 & \texttt{34 36 36 36 36 36 32 36 36 36 36 36 36 36 36 32 36 36 36 36 36 36 36 36}\\
335 & 444734 & 446139 & \texttt{36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 28 36 36 36 36 36 36 36 36}\\
336 & 445816 & 446640 & \texttt{32 38 38 38 38 38 24 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
337 & 446627 & 447422 & \texttt{32 38 38 38 38 38 24 38 36 38 38 38 40 38 38 24 38 38 38 38 38 38 38 40}\\
338 & 447114 & 448582 & \texttt{36 36 36 36 36 36 34 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
339 & 447910 & 449399 & \texttt{36 36 36 36 36 36 32 36 36 36 36 36 36 36 36 32 36 36 36 36 36 36 36 36}\\
340 & 448646 & 450154 & \texttt{34 36 36 36 36 36 34 36 36 36 36 36 36 36 36 32 36 36 36 36 36 36 36 36}\\
341 & 449898 & 450836 & \texttt{28 38 38 38 38 38 28 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
342 & 450835 & 451808 & \texttt{28 40 38 36 38 38 28 38 38 38 38 40 36 38 38 24 38 40 38 38 38 38 36 38}\\
343 & 451626 & 453161 & \texttt{36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 30 36 36 36 36 36 36 36 36}\\
344 & 453158 & 454733 & \texttt{36 36 36 36 36 36 34 36 36 36 36 36 36 36 36 32 36 36 36 36 36 36 36 36}\\
345 & 454616 & 455624 & \texttt{32 38 38 38 38 38 28 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
346 & 455598 & 456633 & \texttt{30 38 38 38 38 38 30 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
347 & 456630 & 457649 & \texttt{30 38 38 40 38 38 30 36 36 38 40 38 38 38 38 22 38 40 36 40 38 38 38 38}\\
348 & 456753 & 457820 & \texttt{32 38 38 38 38 38 26 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
349 & 457670 & 459312 & \texttt{36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 32 36 36 36 36 36 36 36 36}\\
350 & 458406 & 460067 & \texttt{36 36 36 36 36 36 34 36 36 36 36 36 36 36 36 34 36 36 36 36 36 36 36 36}\\
351 & 459813 & 460965 & \texttt{30 38 38 38 38 38 26 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
352 & 460836 & 462016 & \texttt{28 38 38 38 38 38 28 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
353 & 461560 & 462700 & \texttt{34 38 38 38 38 38 28 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
354 & 462659 & 463840 & \texttt{34 38 38 38 38 38 28 36 38 38 38 38 40 38 38 22 42 40 38 38 38 38 36 34}\\
355 & 463698 & 464896 & \texttt{34 38 38 38 38 38 26 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
356 & 464082 & 465231 & \texttt{38 38 38 38 38 38 24 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
357 & 465116 & 466297 & \texttt{38 38 38 38 38 38 24 36 40 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
358 & 466256 & 467475 & \texttt{40 38 38 38 38 38 24 36 40 38 36 38 40 38 38 24 38 38 36 38 38 38 38 38}\\
359 & 467431 & 469225 & \texttt{36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36 36}\\
360 & 469220 & 470583 & \texttt{32 36 38 38 40 36 26 38 40 38 38 38 36 40 36 26 40 40 36 38 38 38 38 38}\\
\end{tabular}
\end{center}
\clearpage
\begin{center}\scriptsize
\begin{tabular}{rrrl}
$i$ & $n'$ & $G$ & $b$ (in the order of $u_1,\dots,u_{24}$)\\ \hline
361 & 470420 & 471744 & \texttt{34 38 38 38 38 38 30 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
362 & 471353 & 472703 & \texttt{32 38 38 38 38 38 32 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
363 & 472682 & 474072 & \texttt{32 38 38 36 38 38 32 38 38 38 38 38 38 38 38 22 38 40 38 38 38 38 38 38}\\
364 & 473579 & 474991 & \texttt{34 38 38 38 38 38 28 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
365 & 474635 & 476076 & \texttt{34 38 38 38 38 38 26 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
366 & 475494 & 476959 & \texttt{32 38 38 38 38 38 30 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
367 & 476487 & 477919 & \texttt{36 38 38 38 38 38 30 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
368 & 477573 & 479095 & \texttt{32 38 38 38 38 38 28 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
369 & 478554 & 480104 & \texttt{30 38 38 38 38 38 30 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
370 & 479647 & 481166 & \texttt{36 38 38 38 38 38 28 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
371 & 480703 & 482251 & \texttt{36 38 38 38 38 38 26 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
372 & 481741 & 483259 & \texttt{38 38 38 38 38 38 30 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
373 & 482439 & 484035 & \texttt{34 38 38 38 38 38 30 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
374 & 483372 & 484994 & \texttt{32 38 38 38 38 38 32 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
375 & 484901 & 486506 & \texttt{38 38 38 38 38 38 28 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
376 & 486432 & 488139 & \texttt{32 38 38 38 38 38 30 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
377 & 487455 & 489190 & \texttt{32 38 38 38 38 38 28 38 38 38 38 38 38 38 38 28 38 38 38 38 38 38 38 38}\\
378 & 488506 & 490210 & \texttt{36 38 38 38 38 38 30 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
379 & 489619 & 491294 & \texttt{38 38 38 38 38 38 32 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
380 & 490585 & 492346 & \texttt{36 38 38 38 38 38 28 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
381 & 491309 & 493030 & \texttt{36 38 38 38 38 38 34 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
382 & 493029 & 494740 & \texttt{36 38 38 38 38 38 32 38 38 38 38 38 38 40 38 22 40 38 38 38 38 38 38 38}\\
383 & 494399 & 496266 & \texttt{34 38 38 38 38 38 28 38 38 38 38 38 38 38 38 28 38 38 38 38 38 38 38 38}\\
384 & 495839 & 497686 & \texttt{38 38 38 38 38 38 28 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
385 & 497295 & 499243 & \texttt{30 38 38 38 38 38 30 38 38 38 38 38 38 38 38 30 38 38 38 38 38 38 38 38}\\
386 & 497771 & 499736 & \texttt{30 38 38 36 40 38 30 38 40 38 38 38 36 38 38 30 38 38 38 38 38 38 38 38}\\
387 & 499444 & 501390 & \texttt{36 38 38 38 38 38 30 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
388 & 501254 & 503250 & \texttt{34 38 38 38 38 38 32 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
389 & 502630 & 504545 & \texttt{38 38 38 38 38 38 36 38 38 38 38 38 38 38 38 22 38 38 38 38 38 38 38 38}\\
390 & 504191 & 506269 & \texttt{32 38 38 38 38 38 32 38 38 38 38 38 38 38 38 28 38 38 38 38 38 38 38 38}\\
391 & 505721 & 507781 & \texttt{38 38 38 38 38 38 28 38 38 38 38 38 38 38 38 28 38 38 38 38 38 38 38 38}\\
392 & 507321 & 509425 & \texttt{36 38 38 38 38 38 32 38 38 38 38 38 38 38 38 26 38 38 38 38 38 38 38 38}\\
393 & 509395 & 511496 & \texttt{36 38 38 38 38 38 36 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
394 & 511136 & 513345 & \texttt{34 38 38 38 38 38 32 38 38 38 38 38 38 38 38 28 38 38 38 38 38 38 38 38}\\
395 & 513050 & 515313 & \texttt{32 38 38 38 38 38 32 38 38 38 38 38 38 38 38 30 38 38 38 38 38 38 38 38}\\
396 & 514650 & 516836 & \texttt{38 38 38 38 38 38 36 38 38 38 38 38 38 38 38 24 38 38 38 38 38 38 38 38}\\
397 & 516772 & 518969 & \texttt{38 40 42 38 38 38 36 38 38 38 38 38 38 36 38 24 38 38 38 38 38 38 36 38}\\
\end{tabular}
\end{center}
\clearpage

\section{Verifier}
The ancillary file \texttt{verify\_sausage4.py} (Python~3 with numpy, scipy and mpmath)
reads the ancillary file \texttt{sausage4\_data.json} and repeats every check. Its source follows.
\begin{lstlisting}[language=Python]
"""Exact certificate: for P = {x in R^4 : <n_k, x> <= b_k}, n_k the 24 roots (+-1,+-1,0,0),
b_k integers, compute G = #(P cap L), L = {x in Z^4: x_i all of the same parity},
and an interval enclosure of V(P + B^4) by Steiner's formula with exact rational
vertices, exact volumes r*sqrt(q), external angles of 2-faces (exact) and of edges
(interval arithmetic). Prints n' = floor((V-k4)/(2k3)) + 2 and checks n' <= G."""
from fractions import Fraction as Fr
from itertools import combinations
import numpy as np, sys, json
from mpmath import iv, mp
from scipy.spatial import ConvexHull
iv.dps = 60

FN = []
for i, j in combinations(range(4), 2):
    for si in (1, -1):
        for sj in (1, -1):
            v = [0]*4; v[i] = si; v[j] = sj; FN.append(v)

def solve4(M, r):
    # exact Gaussian elimination, returns None if singular
    A = [[Fr(x) for x in row] + [Fr(y)] for row, y in zip(M, r)]
    n = 4
    for c in range(n):
        p = next((i for i in range(c, n) if A[i][c] != 0), None)
        if p is None: return None
        A[c], A[p] = A[p], A[c]
        for i in range(n):
            if i != c and A[i][c] != 0:
                f = A[i][c] / A[c][c]
                A[i] = [a - f*b for a, b in zip(A[i], A[c])]
    return tuple(A[i][4] / A[i][i] for i in range(n))

def rank(vecs):
    M = [list(map(Fr, v)) for v in vecs]
    rk = 0; cols = len(M[0]) if M else 0
    for c in range(cols):
        p = next((i for i in range(rk, len(M)) if M[i][c] != 0), None)
        if p is None: continue
        M[rk], M[p] = M[p], M[rk]
        for i in range(len(M)):
            if i != rk and M[i][c] != 0:
                f = M[i][c] / M[rk][c]
                M[i] = [a - f*b for a, b in zip(M[i], M[rk])]
        rk += 1
    return rk

def det(M):
    M = [list(map(Fr, r)) for r in M]; n = len(M); d = Fr(1)
    for c in range(n):
        p = next((i for i in range(c, n) if M[i][c] != 0), None)
        if p is None: return Fr(0)
        if p != c: M[c], M[p] = M[p], M[c]; d = -d
        d *= M[c][c]
        for i in range(c+1, n):
            f = M[i][c] / M[c][c]
            M[i] = [a - f*b for a, b in zip(M[i], M[c])]
    return d

def sub(a, b): return tuple(x - y for x, y in zip(a, b))
def dot(a, b): return sum(x*y for x, y in zip(a, b))

def kvolume(pts, k):
    """exact k-volume of conv(pts) (pts in a k-dim affine subspace of R^4),
    returned as (r, q) meaning r*sqrt(q)."""
    pts = list(pts)
    o = pts[0]
    D = [sub(p, o) for p in pts[1:]]
    # basis of the span: pick k independent difference vectors
    basis = []
    for v in D:
        if rank(basis + [v]) > len(basis): basis.append(v)
        if len(basis) == k: break
    assert len(basis) == k
    # Gram-based volume element: vol = |det(coords)| * sqrt(det Gram(basis))
    Gm = [[dot(a, b) for b in basis] for a in basis]
    q = det(Gm)
    # coordinates of points in basis: solve least squares exactly via Gram
    def coords(p):
        w = sub(p, o); rhs = [dot(w, a) for a in basis]
        # solve Gm c = rhs
        A = [list(Gm[i]) + [rhs[i]] for i in range(k)]
        for c in range(k):
            pv = next(i for i in range(c, k) if A[i][c] != 0)
            A[c], A[pv] = A[pv], A[c]
            for i in range(k):
                if i != c and A[i][c] != 0:
                    f = A[i][c] / A[c][c]; A[i] = [x - f*y for x, y in zip(A[i], A[c])]
        return tuple(A[i][k] / A[i][i] for i in range(k))
    C = [coords(p) for p in pts]
    if k == 1:
        xs = [c[0] for c in C]; r = max(xs) - min(xs)
        return r, q
    Cf = np.array([[float(x) for x in c] for c in C])
    hull = ConvexHull(Cf)
    cen = tuple(sum(c[i] for c in C) / len(C) for i in range(k))
    fact = 1
    for i in range(2, k+1): fact *= i
    r = Fr(0)
    for s in hull.simplices:
        r += abs(det([sub(C[j], cen) for j in s])) / fact
    return r, q

def certify(b, verbose=True):
    A = FN
    m = len(A)
    # vertices
    verts = set()
    for S in combinations(range(m), 4):
        x = solve4([A[k] for k in S], [b[k] for k in S])
        if x is None: continue
        if all(dot(A[k], x) <= b[k] for k in range(m)):
            verts.add(x)
    V = sorted(verts)
    tight = [frozenset(k for k in range(m) if dot(A[k], v) == b[k]) for v in V]
    facets = {}
    for k in range(m):
        vs = [i for i in range(len(V)) if k in tight[i]]
        if len(vs) >= 4 and rank([sub(V[i], V[vs[0]]) for i in vs[1:]]) == 3:
            facets.setdefault(frozenset(vs), k)
    facets = [(k, vs) for vs, k in facets.items()]
    # 4-volume (exact rational)
    r4, q4 = kvolume(V, 4)
    vol4 = iv.mpf(r4.numerator) / r4.denominator * iv.sqrt(iv.mpf(q4.numerator)/q4.denominator)
    tot = vol4
    f3 = iv.mpf(0)
    for k, vs in facets:
        r, q = kvolume([V[i] for i in vs], 3)
        f3 += iv.mpf(r.numerator)/r.denominator * iv.sqrt(iv.mpf(q.numerator)/q.denominator)
    # 2-faces
    f2 = iv.mpf(0); n2 = 0; seen = set()
    for (k1, s1), (k2, s2) in combinations(facets, 2):
        s = s1 & s2
        if len(s) >= 3 and rank([sub(V[i], V[min(s)]) for i in s]) == 2 and s not in seen:
            seen.add(s); n2 += 1
            c = Fr(dot(A[k1], A[k2]), 2)          # cos of angle between unit normals
            phi = {Fr(1, 2): iv.pi/3, Fr(0): iv.pi/2, Fr(-1, 2): 2*iv.pi/3}[c]
            r, q = kvolume([V[i] for i in s], 2)
            f2 += iv.mpf(r.numerator)/r.denominator * iv.sqrt(iv.mpf(q.numerator)/q.denominator) * phi/(2*iv.pi) * iv.pi
    # edges
    facof = [set() for _ in V]
    for fi, (k, vs) in enumerate(facets):
        for v in vs: facof[v].add(fi)
    f1 = iv.mpf(0); n1 = 0
    for i, j in combinations(range(len(V)), 2):
        com = facof[i] & facof[j]
        if len(com) < 3: continue
        inter = frozenset.intersection(*[facets[f][1] for f in com])
        if inter != {i, j}: continue
        n1 += 1
        d = sub(V[j], V[i]); dd = dot(d, d)
        L = iv.sqrt(iv.mpf(dd.numerator)/dd.denominator)
        # project normals orthogonally to d (exact rational), then solid angle in iv
        U = []
        for f in com:
            nv = A[facets[f][0]]
            t = Fr(dot(nv, d)) / dd
            U.append(tuple(Fr(x) - t*y for x, y in zip(nv, d)))
        f1 += L * solid_angle_frac(U, d) * (4*iv.pi/3)

    total = vol4 + f3 + f2 + f1 + iv.pi**2/2
    return dict(V=V, nfac=len(facets), n2=n2, n1=n1, vol4=vol4, f3=f3, f2=f2, f1=f1, total=total)

def solid_angle_frac(U, d):
    """U: rational vectors in R^4 orthogonal to d, spanning a pointed 3-dim cone.
    Returns interval for (solid angle)/(4 pi) inside the 3-space d^perp."""
    # orthonormal basis of d^perp in float for ordering only
    df = np.array([float(x) for x in d]); df /= np.linalg.norm(df)
    Uf = np.array([[float(x) for x in u] for u in U])
    Uf = Uf / np.linalg.norm(Uf, axis=1)[:, None]
    c = Uf.sum(0); c /= np.linalg.norm(c)
    e1 = Uf[0] - (Uf[0]@c)*c; e1 /= np.linalg.norm(e1)
    # e2: unit vector of d^perp orthogonal to c and e1
    M = np.vstack([df, c, e1])
    _, _, vt = np.linalg.svd(M); e2 = vt[-1]
    order = np.argsort(np.arctan2(Uf@e2, Uf@e1))
    Us = [U[i] for i in order]
    # centre direction: sum of the U_i (rational, interior of the cone)
    cen = tuple(sum(u[t] for u in Us) for t in range(4))
    def ivv(u): return [iv.mpf(x.numerator)/x.denominator for x in map(Fr, u)]
    def nrm(u):
        w = ivv(u); s = iv.sqrt(sum(x*x for x in w)); return [x/s for x in w]
    dI = ivv(d)
    C = nrm(cen)
    tot = iv.mpf(0); k = len(Us)
    dn = iv.sqrt(sum(x*x for x in dI))
    for i in range(k):
        a = nrm(Us[i]); bb = nrm(Us[(i+1) % k])
        # |det(C, a, b, d/|d|)| = oriented volume in d^perp
        D4 = det4iv([C, a, bb, [x/dn for x in dI]])
        num = abs(D4)
        den = 1 + sum(x*y for x, y in zip(C, a)) + sum(x*y for x, y in zip(C, bb)) + sum(x*y for x, y in zip(a, bb))
        tot += 2*iv.atan2(num, den)
    return tot/(4*iv.pi)

def det4iv(M):
    # Laplace expansion (4x4), interval entries
    def det3(m):
        return (m[0][0]*(m[1][1]*m[2][2]-m[1][2]*m[2][1]) - m[0][1]*(m[1][0]*m[2][2]-m[1][2]*m[2][0])
                + m[0][2]*(m[1][0]*m[2][1]-m[1][1]*m[2][0]))
    s = iv.mpf(0)
    for c in range(4):
        minor = [[M[r][cc] for cc in range(4) if cc != c] for r in range(1, 4)]
        s += (-1)**c * M[0][c] * det3(minor)
    return s

def count_points(b):
    R = max(b)
    r = np.arange(-R, R+1)
    tot = 0
    An = np.array(FN)
    for x0 in r:
        g = np.stack(np.meshgrid([x0], r, r, r, indexing='ij'), -1).reshape(-1, 4)
        par = g % 2
        g = g[(par == par[:, :1]).all(axis=1)]
        tot += int(((g @ An.T) <= np.array(b)).all(axis=1).sum())
    return tot


# ------------------------------------------------------------------
# Driver (parameters fixed here; no command-line arguments needed)
DATA = "sausage4_data.json"
CHAIN_LOW, CHAIN_HIGH = 347265, 516945   # Chun (Thm 1.6) covers N >= 516946
ONLY_RECORD = False                      # True: check only the n_4^* polytope

def check(b):
    r = certify(b); G = count_points(b)
    k4 = iv.pi**2/2; k3 = 4*iv.pi/3
    q = (r["total"] - k4)/(2*k3)
    fa, fb = int(mp.floor(q.a)), int(mp.floor(q.b))
    assert fa == fb, "enclosure straddles an integer"
    return fa + 2, G, r["total"]

if __name__ == "__main__":
    import os
    here = os.path.dirname(os.path.abspath(__file__))
    D = json.load(open(os.path.join(here, DATA)))
    n, G, V = check(D["record_n4"]["b"])
    print("n_4^* polytope: V(P+B) in", mp.nstr(V.a, 20), "..", mp.nstr(V.b, 20), flush=True)
    print("  n' =", n, " G =", G, " ->", "OK: n_4^* <=" if n <= G else "FAIL", n, flush=True)
    ok_all = n <= G
    if not ONLY_RECORD:
        ivs = []
        for i, x in enumerate(D["chain_N4"]):
            n, G, V = check(x["b"]); ivs.append((n, G))
            print(f"  [{i+1}/{len(D['chain_N4'])}] interval [{n}, {G}]", "ok" if n <= G else "FAIL", flush=True)
            ok_all &= n <= G
        ivs.sort(); cur = CHAIN_LOW
        for a, b2 in ivs:
            if a <= cur: cur = max(cur, b2 + 1)
        cover = cur > CHAIN_HIGH
        print("contiguous cover of [%d, %d]:" % (CHAIN_LOW, CHAIN_HIGH), cover, flush=True)
        ok_all &= cover
    print("RESULT:", "ALL CHECKS PASSED" if ok_all else "SOME CHECK FAILED", flush=True)
    try: input("Appuyez sur Entree...")
    except EOFError: pass
\end{lstlisting}
\end{document}